\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,needspace}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{hyperref}
\definecolor{links}{HTML}{0057B8}
\hypersetup{colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links,pdftitle={The one-sided inverse-radius formula in Banach algebras},pdfauthor={Yaashaa Golovanov},pdfsubject={Revision 2026-12-24d}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{example}{Example}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\A}{\mathcal A}
\newcommand{\C}{\mathbb C}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\B}{\mathcal B}
\numberwithin{equation}{section}
\makeatletter
\renewcommand{\@setauthors}{
  \begin{center}
  \normalsize\authors\par
  \vspace{5pt}
  \small
  AMMOC---An International Math Circle in Honor of\par
  Vladimir Arnold and Jerrold Marsden\par
  \vspace{4pt}
  \href{mailto:golovanov@ammoc.org}{golovanov@ammoc.org}\par
  \href{https://orcid.org/0009-0004-4883-4095}{ORCID 0009-0004-4883-4095}\par
  \end{center}
}
\makeatother
\title[The one-sided inverse-radius formula]{The one-sided inverse-radius formula in Banach algebras}
\author{Yaashaa Golovanov}
\date{24 December 2026}
\begin{document}
\begin{abstract}
For a left-invertible element of a nonzero complex unital Banach algebra, we prove that the distance from zero to its left spectrum equals the supremum of the reciprocals of the spectral radii of its left inverses. This is the conjecture of Zem\'anek recorded in M\"uller's Remark C.8.5. The construction starts from holomorphic left inverses on a disc. After transporting the corresponding defect idempotents, we substitute the algebra element for the scalar variable in a finite polynomial with ordered coefficients. The result gives a single complementary right ideal throughout a smaller disc. The proof also yields left resolvents near compact subsets of simply connected left-invertibility domains. The right-sided and power formulas follow.
\end{abstract}
\maketitle

\section{The inverse radius}\label{sec:inverse}
Let $\A$ be a nonzero complex unital Banach algebra with identity $1$. For $a\in\A$ write $a_\lambda=a-\lambda1$, and let $\rho_\ell(a)$ be the set of $\lambda\in\C$ for which $a_\lambda$ has a left inverse in $\A$. Put $\sigma_\ell(a)=\C\setminus\rho_\ell(a)$. For a left-invertible $a$ define
\[
 d_\ell(a)=\dist(0,\sigma_\ell(a)),\qquad
 s_\ell(a)=\sup_{ba=1}r_{\A}(b)^{-1},
\]
where $r_{\A}$ is the ordinary spectral radius in $\A$ and $1/0=+\infty$. If $ba=1$, then
\begin{equation}\label{eq:neumann}
 G_b(\lambda)=(1-\lambda b)^{-1}b,
 \qquad |\lambda|<r_{\A}(b)^{-1},
\end{equation}
is a left inverse of $a_\lambda$. Indeed $ba_\lambda=1-\lambda b$. Thus $s_\ell(a)\le d_\ell(a)$. Conversely, given $0<t<d_\ell(a)$, can we find $b_t$ with $b_t a=1$ and $r_\A(b_t)^{-1}>t$?

Zem\'anek posed the equality $s_\ell(a)=d_\ell(a)$ as Conjecture~1 of Problem~2.10 in \cite[pp.~102--104]{Zemanek}. By his Theorem~3 the equality is equivalent to the power formula $s_\ell(a^n)=s_\ell(a)^n$ for $n\ge1$, and also, after normalizing $d_\ell(a)=1$, to the existence near every compact subset of the open unit disc of an analytic left-inverse family satisfying the resolvent identity on that compact set. Badea and Mbekhta established the equality for bounded left-invertible Fredholm operators on Banach spaces \cite[Corollary~3.4]{BM97}, and then for operators on complex separable infinite-dimensional Hilbert spaces \cite[Corollary~2.6, p.~2954]{BM99}. M\"uller records the general Banach-algebra equality in Remark C.8.5 \cite[p.~83, (2)]{Muller}.

\begin{theorem}[Inverse-radius formula]\label{thm:radius}
If $a$ is left invertible in $\A$, then
\begin{equation}\label{eq:radius}
 \dist(0,\sigma_\ell(a))=\sup_{ba=1}r_{\A}(b)^{-1}.
\end{equation}
If $a$ is right invertible, with $\sigma_r(a)=\{\lambda:a_\lambda\text{ has no right inverse in }\A\}$, then
\[
 \dist(0,\sigma_r(a))=\sup_{ab=1}r_{\A}(b)^{-1}.
\]
\end{theorem}

Allan's theorem \cite[Corollary, p.~509]{AllanH} supplies holomorphic left inverses on $\rho_\ell(a)$. How can a family of left inverses tell us anything about the spectrum of its value at zero? A \emph{left resolvent} on an open set $V$ is a norm-holomorphic map $G:V\to\A$ satisfying
\begin{equation}\label{eq:resolvent}
 G(\lambda)a_\lambda=1,\qquad G(\lambda)-G(\mu)=(\lambda-\mu)G(\lambda)G(\mu)
\end{equation}
for all $\lambda,\mu\in V$. If $0\in V$ and $b=G(0)$, the two orders of the identity give $G(\lambda)-b=\lambda G(\lambda)b=\lambda bG(\lambda)$. Hence $1+\lambda G(\lambda)$ inverts $1-\lambda b$ on both sides. A left resolvent on a neighborhood of the closed disc of radius $t$ will therefore give the desired $b_t$ (Section~\ref{sec:lift}).

What makes the values at different points compatible? Write \phantomsection\label{sym:leftmult}$L_bx=bx$. For the moment suppose only that $G(\lambda)a_\lambda=1$. Then each $x\in\A$ splits as
\[
 x=a_\lambda G(\lambda)x+\bigl(x-a_\lambda G(\lambda)x\bigr)
       \ \in\ a_\lambda\A\dotplus\ker L_{G(\lambda)}.
\]
Indeed, $G(\lambda)$ kills the second term and recovers the coefficient of $a_\lambda$ in the first. The resolvent identity forces the subspace $\ker L_{G(\lambda)}$ to be fixed. Write $G(\lambda)=(1+(\lambda-\mu)G(\lambda))G(\mu)$ and interchange the parameters to get both kernel inclusions. Conversely, if the kernels agree, $G(\lambda)(1-a_\mu G(\mu))=0$. Substituting $a_\mu=a_\lambda+(\lambda-\mu)1$ gives \eqref{eq:resolvent}. This is the one-sided form of the common-complement criterion \cite[Theorems~2.6--2.7]{BM97}.

There is a restriction on this complement. If $bx=0$, then $b(xy)=(bx)y=0$ for every $y\in\A$. Thus $\ker L_b$ is a right ideal. Conversely, given a complementary right ideal $J$, write $x=a_\lambda z+j$ with $j\in J$ and set $R(x)=z$. The coefficient $z$ is unique since $a_\lambda$ has a left inverse. Thus $R$ is linear, and $xy=a_\lambda zy+jy$ gives $R(xy)=R(x)y$. Taking $x=1$ shows that $R$ is left multiplication by $R(1)$. Since $R(a_\lambda)=1$, this recovers a left inverse in $\A$.

For operators on complex separable infinite-dimensional Hilbert spaces, Badea and Mbekhta obtain a left resolvent on each connected open set with compact closure in the left resolvent set \cite[Lemma~2.1]{BM99}. Here we must find one right ideal in $\A$ that complements all the $a_\lambda\A$ near a prescribed compact set. How might one choice serve at many points?

\emph{A model for the choice.} First consider the simpler task of finding a common complementary subspace for operator ranges. On the Hardy space $X=H^2(\mathbb D)$ of power series with square-summable coefficients, let $T=M_z$ be multiplication by $z$. The backward shift $B$ drops the first coefficient, so $BT=I$ and $\norm B=1$. For $|\lambda|<1$, formula~\eqref{eq:neumann} gives the left inverse $D_\lambda=(I-\lambda B)^{-1}B$. The difference $x-(T-\lambda I)D_\lambda x$ belongs to $\ker D_\lambda=\ker B$, so it is constant. Evaluating at $\lambda$ gives
\[
 x(z)=(z-\lambda)(D_\lambda x)(z)+x(\lambda).
\]
Thus $\operatorname{Ran}(T-\lambda I)$ consists precisely of the functions vanishing at $\lambda$. Two representatives of a class modulo this range need only agree at $\lambda$.

For instance, $g_\lambda(z)=1-2(z-\lambda)$ spans a complement since $g_\lambda(\lambda)=1$. Can we keep the line chosen at zero? Already at $\lambda=1/2$ its generator $g_0(z)=1-2z$ belongs to the range. Yet we can keep the prescribed value at every point. On the diagonal we get $g(z)=g_z(z)=1$.

For a polynomial family $F(\lambda,z)=\sum_j(\lambda-\lambda_0)^j f_j(z)$ with $f_j\in X$, the diagonal $F(z,z)$ belongs to $X$ since it is a finite sum of $(T-\lambda_0 I)^jf_j$. Its span complements the ranges wherever $F(\lambda,\lambda)\ne0$. Why stop at polynomials? The series $\sum_{j\ge0}\lambda^j z^j$ converges in $X$ for every $|\lambda|<1$, but its diagonal $\sum_{j\ge0}z^{2j}$ has infinitely many coefficients equal to one and lies outside $X$.

In the algebra, a linear map $\Lambda_\lambda$ that vanishes on $a_\lambda\A$ plays the role of evaluation. Indeed, $a-\lambda_0 1=a_\lambda+(\lambda-\lambda_0)1$ gives
\[
 \Lambda_\lambda((a-\lambda_0 1)x)=(\lambda-\lambda_0)\Lambda_\lambda(x).
\]
We can therefore replace the scalar variable in a polynomial by left multiplication and keep the same coordinate. To use this observation we must first put the coordinates for different $\lambda$ in one space. Then a single polynomial approximation will suffice.

\begin{theorem}[Compact subsets of simply connected domains]\label{thm:compact}
Let $U\subset\rho_\ell(a)$ be a simply connected planar domain, $K\subset U$ compact and $\lambda_0\in U$. There exist a connected open set $V$ with $K\cup\{\lambda_0\}\subset V$ and $\overline V$ compact in $U$, an idempotent $w\in\A$, and a left resolvent $G$ on $V$ such that
\begin{equation}\label{eq:complement}
 \A=a_\lambda\A\dotplus w\A,\qquad \ker L_{G(\lambda)}=w\A\quad(\lambda\in V).
\end{equation}
The direct sums are topological.
\end{theorem}

\subsection*{Origins of the investigation and related work}
The question grew out of my work on Mbekhta's problems concerning spectral distances. In the earlier paper \cite[Theorem~1.1]{Golovanov}, I considered multiplication by $z$ on a Hilbert space with a weighted sampling norm. No left inverse in that example attains the reciprocal-radius supremum. Yet the supremum is equal to the left spectral distance. This distinction led me back to Zem\'anek's conjecture and to M\"uller's C.8.5: could I establish the equality without requiring an extremal inverse?

My own subsequent investigation turned to fixed complements on prescribed compact sets. The objective was to choose a single complement that would work near each prescribed compact set, without requiring the same complement throughout the whole component.

The appearance of the recent preprints on the invariant subspace problem had prompted me to involve AI in my investigation. While working towards answers to Problems \href{https://hexagonmath.org/2612.05081v1}{4.8} and \href{https://hexagonmath.org/2612.05590v1}{3.8}, I continued in parallel to work on other questions of Müller's \cite{Orbits} that had occupied me for years, albeit with the assistance of AI in the past two weeks—to see how much further I could get with problems I had lived with for years. 

December 7 was crucial; the finite polynomial construction, developed with the assistance of Astra (OpenAI), had yielded the simply connected compact-subset theorem, the inverse-radius formula, and the power formula. The key was to approximate the holomorphic transport by a polynomial and then substitute the algebra element into this finite polynomial, with the coefficients in the prescribed multiplication order, rather than attempt to evaluate an infinite power series at the algebra element.

The proof of analytic selection given here uses a direct specialization of Allan's argument. Towards the end, it was Claude (Anthropic) who presented the disc proof first, since Taylor approximation already suffices for the inverse-radius equality. 

Sections~\ref{sec:selection}--\ref{sec:lift} prove the equality using elementary Banach-algebra spectral theory and Banach-valued holomorphy. The reader interested first in the substitution can start at Lemma~\ref{lem:lift}, taking the holomorphic families $c$ and $u$ from Section~\ref{sec:selection} as given. On discs, geometric series suffice in Lemma~\ref{lem:selection} and Taylor polynomials approximate $u$. Section~\ref{sec:compact} uses a Riemann map and scalar Runge approximation for general simply connected domains, then returns to the \hyperref[sym:hardy]{Hardy-space example}. Section~\ref{sec:scope} compares the formulations of Zem\'anek and M\"uller. For notation, see \hyperref[notation]{page~\pageref*{notation}}.

\section{Selecting and transporting the defect}\label{sec:selection}
We first need a holomorphic choice of left inverses. If $ba_\lambda=1$ and $a_\lambda v=0$ in a unital representation of $\A$, then $v=b(a_\lambda v)=0$. Can a failure to solve all the equations at once be detected by such a vector at a single point? We use Allan's localization argument \cite{AllanI,AllanH}.
\begin{lemma}[Selection on a filled compact set]\label{lem:selection}
Let $E\subset\rho_\ell(a)$ be nonempty and compact with connected complement in $\C$. There is a continuous $c:E\to\A$, holomorphic on $\operatorname{int}E$, with $c(\lambda)(a-\lambda1)=1$ on $E$.
\end{lemma}
\begin{proof}
\phantomsection\label{sym:polycl}Let $\mathcal P(E,\A)$ be the uniform closure of $\A$-valued polynomials on $E$, a unital Banach algebra under pointwise multiplication. Write $z$ for the central function $\lambda\mapsto\lambda1$ and $f=a-z$. A left inverse of $f$ in this algebra would solve all the equations at once.

Suppose none exists. Then $\mathcal P(E,\A)f$ is a proper left ideal. In the quotient by any proper left ideal $M$ containing it, left multiplication by $f$ kills the nonzero vector $1+M$. We would have the desired contradiction if $z$ acted there as a scalar $\lambda\in E$, for then $f$ would act as $a-\lambda1$.

How can we force a central element to act as a scalar? Its eigenspaces would be invariant under the entire algebra. To exclude all nontrivial invariant subspaces, take $M$ maximal among proper left ideals containing $f$, by Zorn's lemma. Its closure is still proper since every element sufficiently close to $1$ is invertible. Thus $M$ is closed.

On the nonzero Banach space $Y=\mathcal P(E,\A)/M$, each $g$ acts by the bounded map $h+M\mapsto gh+M$, well defined since $M$ is a left ideal. Every invariant linear subspace for these maps lifts to a left ideal containing $M$. Hence the subspace is $0$ or $Y$, whether or not it is closed.

We need not assume the operator $Z$ induced by $z$ has an eigenvalue. Choose $\lambda$ in its nonempty spectrum. Since $Z$ commutes with all the maps above, both the kernel and the range of $Z-\lambda I$ are invariant. If $Z-\lambda I$ were nonzero, it would be injective and onto. The bounded inverse theorem would contradict $\lambda\in\sigma(Z)$. Thus $Z=\lambda I$.

If $\mu\notin E$, the scalar reciprocal $(\zeta-\mu)^{-1}$ is a uniform limit of polynomials on $E$. For a closed disc centered at $\lambda_0$ this follows by expanding in a geometric series in $(\zeta-\lambda_0)/(\mu-\lambda_0)$. For general $E$ it follows by scalar Runge approximation, since the complement is connected and the reciprocal is holomorphic near $E$. The scalar polynomial approximants, multiplied by $1$, converge in $\mathcal P(E,\A)$ to the pointwise reciprocal $(z-\mu1)^{-1}$. Its action on $Y$ inverts $Z-\mu I$ on both sides. Thus $\sigma(Z)\subset E$ and $\lambda\in E$.

Now $f$ acts on $Y$ as the constant $a-\lambda1$. A left inverse of this constant acts on $Y$ as well, so $f$ acts injectively. This contradicts $f(1+M)=0$. Thus $f$ has a left inverse $c\in\mathcal P(E,\A)$, which is continuous on $E$ and norm-holomorphic on its interior by uniform approximation.
\end{proof}

Maximality and centrality made the variable scalar. Connectedness of the complement entered only when we had to place that scalar in $E$ by inverting $z-\mu1$ for each $\mu$ outside $E$.

On a domain where $c$ is a holomorphic left inverse put \phantomsection\label{sym:defect}$p_\lambda=1-a_\lambda c(\lambda)$. This idempotent projects by left multiplication onto the moving complement $\ker L_{c(\lambda)}$, since $c(\lambda)p_\lambda=0$ and $c(\lambda)x=0$ implies $p_\lambda x=x$. Thus $p_\lambda x$ represents the class of $x$ modulo $a_\lambda\A$. But these representatives lie in different spaces $p_\lambda\A$. How can we measure the error of one proposed choice for all $\lambda$?

Fix $e=p_{\lambda_0}$. If $p_\lambda=u_\lambda e u_\lambda^{-1}$, then $u_\lambda^{-1}$ carries $p_\lambda\A$ onto $e\A$. There we can compare all the representatives. Sending $e\A$ back by $u_\lambda$ would only recover $p_\lambda\A$, so we would still have to find a fixed ideal in the original algebra. Write $\A^\times$ for the invertible elements of $\A$. We give Kato's argument \cite[Ch.~II, \S4.2, pp.~99--102]{Kato} in $\A$ itself.
\begin{lemma}[Transport of idempotents]\label{lem:transport}
Let $W$ be a simply connected planar domain and let $p:W\to\A$ be holomorphic with $p^2=p$. For $\lambda_0\in W$ and $e=p(\lambda_0)$, there is a holomorphic $u:W\to\A^\times$ with $u(\lambda_0)=1$ and $p=u e u^{-1}$.
\end{lemma}
\begin{proof}
If $p=ueu^{-1}$ and $H=u'u^{-1}$, differentiation gives $Hp-pH=p'$. Which parts of $H$ does this equation determine? From $p^2=p$ we have $p'p+pp'=p'$ and $pp'p=0$. Multiplying the commutator equation on the right and on the left by $p$ gives, respectively,
\[
 (1-p)Hp=p'p,\qquad pH(1-p)=-pp'.
\]
The two diagonal terms $pHp$ and $(1-p)H(1-p)$ commute with $p$. Setting them to zero gives \phantomsection\label{sym:transport}$H=p'p-pp'$, and indeed $Hp-pH=p'p+pp'=p'$.

We now solve $u'=Hu$ in $\A$. Set $U_0=1$ and recursively let
\[
 U_{j+1}(\lambda)=\int_{\lambda_0}^{\lambda}H(\zeta)U_j(\zeta)\,d\zeta.
\]
Each integrand is holomorphic and has a primitive on $W$ by the simply connected Cauchy theorem, applied to scalar functionals and then to the Banach-valued integral. The integral is therefore path independent. Along a piecewise smooth path of length $l$ on which $\|H\|\le M$, successive integration gives
$\|U_j(\lambda)\|\le\|1\|(Ml)^j/j!$. The same estimate with $l$ replaced by the prefix length holds at each intermediate point, and integrating that estimate proves the next one. On any compact subset of $W$ one can choose paths of uniformly bounded length in a fixed compact subset of $W$. Cover the set by finitely many open discs whose closures lie in $W$, join their centers to $\lambda_0$ by fixed polygonal paths, and append a radius segment. Thus $u=\sum_{j\ge0}U_j$ converges locally uniformly and satisfies $u'=Hu$, $u(\lambda_0)=1$. The same construction in the opposite multiplication order solves $v'=-vH$, $v(\lambda_0)=1$. We have $(vu)'=0$, so $vu=1$. Near $\lambda_0$, $u$ is invertible by continuity and the Neumann series, so $uv=1$ there. The identity theorem (applied to continuous scalar functionals) gives $uv=1$ throughout $W$. Hence $u^{-1}=v$. Finally,
\[
 (u^{-1}pu)'=u^{-1}(p'+pH-Hp)u=0.
\]
Its initial value is $e$, proving the lemma.
\end{proof}
\Needspace{14\baselineskip}
\section{Polynomial lifting and the disc proof}\label{sec:lift}
We can now compare representatives in $e\A$. The diagonal in Section~\ref{sec:inverse} suggests a way back to the original algebra. Can we find a fixed representative whose coordinate is close to the prescribed one, then correct the coordinate inside $e\A$?

\begin{lemma}[Fixed complement from a polynomial]\label{lem:lift}
Let $W$ be a simply connected domain in $\rho_\ell(a)$, let $c$ be a holomorphic left inverse of $a_\lambda$ on $W$, and let $u$ be the normalized transport of $p_\lambda=1-a_\lambda c(\lambda)$ from Lemma~\ref{lem:transport} at $\lambda_0\in W$, with $e=p_{\lambda_0}$. Suppose $E_1\subset W$ is compact with $\lambda_0\in\operatorname{int}E_1$ and connected interior. If $u$ can be approximated uniformly on $E_1$ by $\A$-valued polynomials, then there exist an idempotent $w$ and a left resolvent on $\operatorname{int}E_1$ satisfying \eqref{eq:complement} there.
\end{lemma}
\begin{proof}
The equation $c(\lambda)a_\lambda=1$ gives
\[
 p_\lambda^2=p_\lambda,\quad p_\lambda a_\lambda=0,\quad \ker L_{p_\lambda}=a_\lambda\A.
\]
Indeed, $p_\lambda x=0$ forces $x=a_\lambda c(\lambda)x$, and $p_\lambda$ annihilates $a_\lambda\A$. If $e=0$, then $p_\lambda=0$ on $W$, so $c(\lambda)=a_\lambda^{-1}$. Take $G(\lambda)=c(\lambda)$ and $w=q_\lambda=0$. Assume $e\ne0$.

\emph{Choosing representatives.} Project onto $p_\lambda\A$ and then carry the result back to $e\A$. This gives the coordinate
\[
 \phantomsection\label{sym:coordinate}\Lambda_\lambda(x)=u_\lambda^{-1}p_\lambda x=e u_\lambda^{-1}x,
 \qquad \ker\Lambda_\lambda=a_\lambda\A.
\]
Every $z\in e\A$ has the representative $u_\lambda z$ since $\Lambda_\lambda(u_\lambda z)=z$. We seek a fixed map $S:e\A\to\A$ whose image supplies one representative of every class for each $\lambda$. It suffices that $\Lambda_\lambda S$ be invertible on $e\A$. Indeed, the representative of $x$ is then $Sz$ with $z=(\Lambda_\lambda S)^{-1}\Lambda_\lambda(x)$.

As in Section~\ref{sec:inverse}, we respect right multiplication by asking that $S(zy)=S(z)y$ for $z\in e\A$, $y\in\A$. Then $S(z)=S(ez)=wz$ with $w=S(e)=we$. Conversely any $w=we$ defines such an $S$ with image $w\A$. Now $\Lambda_\lambda S$ is left multiplication on $e\A$ by $h_\lambda=\Lambda_\lambda(w)\in e\A e$. This smaller algebra, the corner $e\A e$, has identity $e$ and is closed, being the range of the bounded projection $x\mapsto exe$.

We have a moving solution $w_\lambda=u_\lambda e$ with $\Lambda_\lambda(w_\lambda)=e$. It suffices to find a fixed $w=we$ for which $\Lambda_\lambda(w)$ stays at distance strictly less than one from $e$. Approximate $u_\lambda$ by a polynomial $P(\lambda)$. If we can preserve the class of $P(\lambda)e$ exactly, the only error will come from this approximation.

\emph{Removing the parameter.} Suppose first that $\lambda_0=0$ and $P(\lambda)=1+\lambda d$. To represent $P(\lambda)e$ modulo $a_\lambda\A$ we can add any element of that right ideal. Can we choose $x$ so that the following expression is independent of $\lambda$?
\[
 e+\lambda de+(a-\lambda1)x=e+ax+\lambda(de-x).
\]
Taking $x=de$ leaves $e+ade$. The order matters. Reversing $a$ and $d$ would leave the difference $d(a-\lambda1)e$, which can lie outside the right ideal. For instance, at $\lambda=0$ take $d=c(0)$. Then $dae=e\notin a\A$, since $ea=0$ and $e^2=e\ne0$.

For general $\lambda_0$, the same cancellation works for every power. Since $eu_\lambda^{-1}a_\lambda=0$, we have
\begin{equation}\label{eq:pencil}
 e u_\lambda^{-1}(a-\lambda_0 1)^j=(\lambda-\lambda_0)^j e u_\lambda^{-1}\qquad(j\ge0).
\end{equation}
Indeed, $(a-\lambda_0 1)^j-(\lambda-\lambda_0)^j1$ factors with $a_\lambda$ on the left for $j\ge1$. Multiplying on the right by $d_j e$ keeps the difference in $a_\lambda\A$. Thus for $P(\lambda)=\sum_{j=0}^m(\lambda-\lambda_0)^j d_j$ we take
\begin{equation}\label{eq:w}
 w=\sum_{j=0}^m(a-\lambda_0 1)^j d_j e.
\end{equation}
This single $w$ represents the class of $P(\lambda)e$ in every quotient space $\A/a_\lambda\A$. Indeed,
\[
 w-P(\lambda)e\in a_\lambda\A,\qquad
 \Lambda_\lambda(w)=\Lambda_\lambda(P(\lambda)e).
\]
Thus the error in the coordinate is exactly $eu_\lambda^{-1}(P(\lambda)-u_\lambda)e$. We need no estimate of $\norm{w-u_\lambda e}$.

\emph{Making the choice uniform.} The last factor in \eqref{eq:w} gives $we=w$. Invertibility of $h_\lambda$ suffices to choose the representatives. To make $w$ itself the idempotent promised in the lemma we also arrange $ew=e$, for then $w^2=w(ew)=w$. At $\lambda_0$, \eqref{eq:pencil} gives $e(a-\lambda_0 1)^j=0$ for $j\ge1$, so $ew=ed_0e$. We therefore interpolate $u_{\lambda_0}=1$ by taking $d_0=1$.

Replacing an approximant $P_0$ by $P=P_0+1-P_0(\lambda_0)$ at most doubles its uniform error. Since $e u_\lambda^{-1}$ is bounded on $E_1$, we can choose $P$ with
\[
 \sup_{\lambda\in E_1}\norm{e u_\lambda^{-1}(P(\lambda)-u_\lambda)e}<1/2.
\]
For this $P$, the element $w$ is idempotent and the coordinate identity gives
\[
 h_\lambda=e u_\lambda^{-1}w=e u_\lambda^{-1}P(\lambda)e,\qquad \norm{h_\lambda-e}<1/2
\]
on $E_1$. Hence \phantomsection\label{sym:corner}$k_\lambda=e+\sum_{n\ge1}(e-h_\lambda)^n$ converges uniformly there, is holomorphic on $\operatorname{int}E_1$ and satisfies $h_\lambda k_\lambda=k_\lambda h_\lambda=e$ in $e\A e$.

\emph{Recovering the left inverse.} The equation $h_\lambda z=\Lambda_\lambda(x)$ now gives $z=k_\lambda\Lambda_\lambda(x)$. Thus $wz=q_\lambda x$ with \phantomsection\label{sym:projection}$q_\lambda=w k_\lambda e u_\lambda^{-1}$. The image $w\A$ is fixed, although the projection onto it can vary. Indeed,
\[
 q_\lambda w=w k_\lambda h_\lambda=w,\qquad
 e u_\lambda^{-1}q_\lambda=h_\lambda k_\lambda e u_\lambda^{-1}=e u_\lambda^{-1}.
\]
By its formula $q_\lambda\A\subset w\A$, and the first identity shows that $L_{q_\lambda}$ fixes $w\A$. It is therefore a projection onto $w\A$. Its formula and the second identity give $\ker L_{q_\lambda}=\ker\Lambda_\lambda=a_\lambda\A$. Since $w^2=w$, we also have $wq_\lambda=q_\lambda$. Thus $q_\lambda a_\lambda=0$ and $p_\lambda q_\lambda=p_\lambda$, the latter by multiplying the second identity by $u_\lambda$. We now retain the original inverse on $a_\lambda\A$ and make it vanish on the fixed complement $w\A$. The projection $1-q_\lambda$ removes precisely that complement. Define
\[
 G(\lambda)=c(\lambda)(1-q_\lambda).
\]
All the parameter-dependent factors are holomorphic. Since $q_\lambda a_\lambda=0$, we have $G(\lambda)a_\lambda=1$, while $p_\lambda q_\lambda=p_\lambda$ gives
\[
 a_\lambda G(\lambda)=(1-p_\lambda)(1-q_\lambda)=1-q_\lambda.
\]
Since $G(\lambda)w=0$, while $G(\lambda)x=0$ implies $x=q_\lambda x\in w\A$, we have $\ker L_{G(\lambda)}=w\A$. Finally $G(\lambda)q_\mu=0$ for every pair of parameters, and
\[
 G(\lambda)=G(\lambda)a_\mu G(\mu)
           =G(\mu)+(\lambda-\mu)G(\lambda)G(\mu).
\]
This proves the resolvent identity and \eqref{eq:complement}.
\end{proof}

\Needspace{15\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:radius}]
Recall that $\sigma_\ell(a)$ is nonempty and compact \cite[Theorem~8.8(i), p.~71]{Muller}. To see this directly, apply \eqref{eq:neumann} to any left-invertible translate. It gives a continuous local left inverse, so $\rho_\ell(a)$ is open. If a boundary point of the ordinary spectrum belonged to $\rho_\ell(a)$, this local inverse would agree with the ordinary inverse along a sequence of resolvent points approaching it. Passing to the limit in the right inverse identity would give a two-sided inverse there. Thus $\partial\sigma(a)\subset\sigma_\ell(a)\subset\sigma(a)$. Since $0\notin\sigma_\ell(a)$, we have $0<d=d_\ell(a)<\infty$.

\phantomsection\label{sym:discs}Fix $0<t<d$. To obtain a left resolvent on a neighborhood of $\{|\lambda|\le t\}$ and leave room for Taylor approximation, choose $t<t_1<t_2<d$. Use Lemma~\ref{lem:selection} on $E_2=\{|\lambda|\le t_2\}$ to get a holomorphic left inverse on $W=\operatorname{int}E_2$. Transport its defect idempotents by Lemma~\ref{lem:transport} with $\lambda_0=0$. The Taylor polynomials of $u$ at zero converge uniformly on $E_1=\{|\lambda|\le t_1\}$ and have constant coefficient $1$. Lemma~\ref{lem:lift} therefore gives a left resolvent on the open disc of radius $t_1$. Let $b=G(0)$, so $ba=1$. As in Section~\ref{sec:inverse}, \eqref{eq:resolvent} gives $G(\lambda)-b=\lambda G(\lambda)b=\lambda bG(\lambda)$, whence
\[
 (1-\lambda b)(1+\lambda G(\lambda))=(1+\lambda G(\lambda))(1-\lambda b)=1
\]
throughout that disc. In particular $1-\lambda b$ is invertible for $|\lambda|\le t$. For every $\nu$ with $|\nu|\ge 1/t$, substituting $\lambda=\nu^{-1}$ gives invertibility of $b-\nu1$. Compactness of the ordinary spectrum yields $r_\A(b)<1/t$. Hence $s_\ell(a)\ge r_\A(b)^{-1}>t$. Letting $t$ increase to $d$ proves \eqref{eq:radius}. The right-sided formula follows in the opposite algebra, in which the powers and the ordinary spectrum of each individual element are unchanged.
\end{proof}

This argument gives no bound on $m$ or $\norm{G(0)}$ in terms of $d_\ell(a)$ alone.

\section{Compact sets in a simply connected domain}\label{sec:compact}
A Riemann map lets us enclose the compact set in nested Jordan regions. A polynomial in the inverse map need not be a polynomial in $\lambda$, as required for \eqref{eq:pencil}. We therefore use the larger region for holomorphic transport and the smaller one for polynomial approximation in $\lambda$.
\begin{lemma}[Nested compact neighborhoods]\label{lem:neighborhood}
If $U$ is a simply connected planar domain and $S\subset U$ is compact, there are nested compact Jordan regions $E_1\subset\operatorname{int}E_2\subset E_2\subset U$ with $S\subset\operatorname{int}E_1$. Their interiors are simply connected and their complements in $\C$ are connected.
\end{lemma}
\begin{proof}
For $U=\C$ take two concentric closed discs containing $S$ in the smaller interior. Otherwise let $\phi:\mathbb D\to U$ be a Riemann map. Compactness of $\phi^{-1}(S)$ gives $0<t_1<t_2<1$ with $\phi^{-1}(S)\subset\{|z|<t_1\}$. Set $E_j=\phi(\{|z|\le t_j\})$. Each boundary is a Jordan curve, and by the Jordan curve theorem its bounded complementary region is exactly the image of the interior disc. This proves the claims.
\end{proof}

\begin{lemma}[Polynomial approximation in the original variable]\label{lem:approx}
For the regions in Lemma~\ref{lem:neighborhood}, every $\A$-valued holomorphic function on $\operatorname{int}E_2$ is uniformly approximable on $E_1$ by $\A$-valued polynomials in $\lambda$. If $\lambda_0\in E_1$, the approximants can interpolate its value at $\lambda_0$ exactly.
\end{lemma}
\begin{proof}
Let $u$ be such a function. For the regions of Lemma~\ref{lem:neighborhood} take as contour $\Gamma$ the image of $|z|=t$ with $t_1<t<t_2$, or an intermediate circle when $U=\C$. Orient it positively. Cauchy's formula, applied first to continuous linear functionals, gives
\[
 u(\lambda)=\frac{1}{2\pi i}\int_\Gamma\frac{u(\zeta)}{\zeta-\lambda}\,d\zeta
 \qquad(\lambda\in E_1).
\]
Separation of $\Gamma$ from $E_1$ makes the integrand jointly continuous on $\Gamma\times E_1$. Riemann sums therefore approximate $u$ uniformly on $E_1$ by finite sums of terms $b_j/(\zeta_j-\lambda)$ with $b_j\in\A$ and $\zeta_j\in\Gamma$. Since $\C\setminus E_1$ is connected, scalar Runge approximation applies to each reciprocal. Replacing an approximant $P_0$ by $P_0+u(\lambda_0)-P_0(\lambda_0)$ enforces interpolation at a cost of at most twice the original error.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:compact}]
Take $E_1,E_2$ from Lemma~\ref{lem:neighborhood} for $K\cup\{\lambda_0\}$. By Lemma~\ref{lem:selection} there is a holomorphic left inverse on $W=\operatorname{int}E_2$, and Lemma~\ref{lem:transport} supplies $u$ there. Lemma~\ref{lem:approx} verifies the approximation hypothesis of Lemma~\ref{lem:lift} on $E_1$. It gives $w,G$ with \eqref{eq:complement} on $V=\operatorname{int}E_1$, a connected neighborhood of $K\cup\{\lambda_0\}$ whose closure is compact in $U$.
\end{proof}

When $\A=\B(X)$ and $a=T$, the identities $G(\lambda)(T-\lambda I)=I$ and $(T-\lambda I)G(\lambda)=I-q_\lambda$ imply $\operatorname{Ran}(T-\lambda I)=\ker q_\lambda$. Since $q_\lambda w=w$ and $wq_\lambda=q_\lambda$, the complement is $q_\lambda X=wX$ for every $\lambda\in V$. In the case $e=0$, the complement is zero.

\Needspace{16\baselineskip}
\begin{example}[The substitution on a Hardy space]
Return to \phantomsection\label{sym:hardy}$X=H^2(\mathbb D)$ and $T=M_z$ of Section~\ref{sec:inverse}. Let $g_\lambda\in X$ vary holomorphically with $g_\lambda(\lambda)=1$. Point evaluation is norm-holomorphic in $\lambda$ by the coefficient series, so $p_\lambda x=x(\lambda)g_\lambda$ defines holomorphic projections. To obtain a left inverse with this defect, first subtract $x(\lambda)g_\lambda$, then divide by $z-\lambda$. The division formula of Section~\ref{sec:inverse} gives $c(\lambda)=D_\lambda(I-p_\lambda)$, with $c(\lambda)(T-\lambda I)=I$ and $(T-\lambda I)c(\lambda)=I-p_\lambda$.

Apply Lemma~\ref{lem:transport} at $\lambda_0=0$, so $eX=\C g_0$. The vector $u_\lambda g_0$ spans $\C g_\lambda$. On any closed subdisc $|\lambda|\le t$, $0<t<1$, the Taylor polynomials of $u$ converge uniformly. For a sufficiently accurate Taylor polynomial $P$, Lemma~\ref{lem:lift} and \eqref{eq:w} give
\[
 (wg_0)(z)=\sum_j z^j(d_jg_0)(z)=(P(z)g_0)(z).
\]
This is the diagonal from Section~\ref{sec:inverse}, now applied to $F(\lambda,z)=(P(\lambda)g_0)(z)$. What keeps the diagonal from vanishing? Since $h_\lambda$ is invertible on $eX$, we have
\[
 (wg_0)(\lambda)g_\lambda=p_\lambda wg_0=u_\lambda h_\lambda g_0\ne0 .
\]
Thus $\C wg_0$ complements every range hyperplane on the chosen disc.
\end{example}

\section{Equivalent formulations and scope}\label{sec:scope}
\begin{corollary}[Power formula]\label{cor:power}
For every left-invertible $a\in\A$ and integer $n\ge1$, $s_\ell(a^n)=s_\ell(a)^n$.
\end{corollary}
\begin{proof}
For commuting elements $x,y$, the product $xy$ is left invertible exactly when both are left invertible. Indeed, if $ux=vy=1$ then $(vu)xy=1$, and if $cxy=1$ then $(cx)y=(cy)x=1$. Factor $a^n-\mu1$ into the commuting factors $a-\zeta_j1$, where the $\zeta_j$ are the roots of $z^n-\mu$, with multiplicity. This proves $\sigma_\ell(a^n)=\{\lambda^n:\lambda\in\sigma_\ell(a)\}$, including $\mu=0$. Since $ba=1$ implies $b^na^n=1$, Theorem~\ref{thm:radius} applies to $a^n$ and yields
\[
 s_\ell(a^n)=d_\ell(a^n)=d_\ell(a)^n=s_\ell(a)^n.\qedhere
\]
\end{proof}

Theorem~\ref{thm:radius}, Corollary~\ref{cor:power}, and Theorem~\ref{thm:compact} for compact subsets of the disc of radius $d_\ell(a)$ establish all three assertions in Zem\'anek's Problem~2.10 \cite[pp.~102--104]{Zemanek}. Their equivalence is his Theorem~3.

\Needspace{11\baselineskip}
What replaces evaluation in another space? Let $T\in\B(X)$ and let $\Lambda_\lambda:X\to Y$ be a uniformly bounded family of operators between Banach spaces, indexed by a nonempty compact set $K\subset\C$, with $\ker \Lambda_\lambda=\operatorname{Ran}(T-\lambda I)$. Suppose there are bounded linear right inverses $R_\lambda:Y\to X$ which admit uniform polynomial approximation in operator norm on $K$. For an approximant $P(\lambda)=\sum_j\lambda^j C_j$ we have
\[
 \Lambda_\lambda T=\lambda \Lambda_\lambda,\qquad
 S=\sum_j T^j C_j,\qquad \Lambda_\lambda S-I_Y=\Lambda_\lambda(P(\lambda)-R_\lambda).
\]
Once $\sup_K\norm{\Lambda_\lambda}\sup_K\norm{P(\lambda)-R_\lambda}<1$, every $\Lambda_\lambda S$ is invertible. Then $S(\Lambda_\lambda S)^{-1}\Lambda_\lambda$ fixes $SY$ and has kernel $\ker \Lambda_\lambda$, so $SY$ is a common complement. In the algebra we also respected right multiplication to obtain a right ideal.

Simple connectivity supplied both single-valued transport and the enclosing regions needed for polynomial approximation. On discs we may choose afresh for each $0<t<d_\ell(a)$. For the resulting $b_t=G_t(0)$ we have $t<r_\A(b_t)^{-1}\le d_\ell(a)$. As $t$ increases to $d_\ell(a)$, the reciprocal radii converge to $d_\ell(a)$ by these inequalities. We need no convergence of the inverses $b_t$ themselves.

There is a distinction in the formulation in M\"uller's C.8.5. The disc in the compact-set sentence on p.~83 has radius $s_\ell(a)$. Existence near a nonempty compact subset of that disc follows already from \eqref{eq:neumann}. Choose $b$ with $ba=1$ and reciprocal radius exceeding the largest modulus in the compact set. The ordinary inverse identity for $1-\lambda b$ gives the resolvent identity for $G_b$, since those inverses commute with $b$. Zem\'anek's Conjecture~3 uses the left-invertibility radius $d_\ell(a)$ (normalized to one). Equation \eqref{eq:radius} identifies the two discs.

In the weighted multiplication example \cite[Theorem~1.1]{Golovanov}, no left inverse attains the supremum and no left resolvent exists on the whole disc. The complement in Theorem~\ref{thm:compact} may depend on $K$. For operators, the companion paper \cite[Theorems~1.1--1.2]{Companion} treats both range and kernel complements and exhibits an annulus on which even a compact circle can obstruct their simultaneous choice.

\par\medskip
\section*{Notation used in the construction}\label{notation}
\begingroup
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.16}
\newcommand{\noteref}[2]{\hyperref[#2]{\S\ref*{#1}, p.~\pageref*{#2}}}
\newcommand{\notegroup}[1]{\multicolumn{3}{@{}l}{\itshape #1}\\[1pt]}
\noindent
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}p{.24\linewidth}p{.54\linewidth}r@{}}
\hline
\textsc{Symbol} & \textsc{Meaning} & \textsc{Location}\\
\hline
\notegroup{Spectral quantities and domains}
$a_\lambda,\ \rho_\ell(a),\ \sigma_\ell(a)$ & $a-\lambda1$, left resolvent set, left spectrum & \noteref{sec:inverse}{sec:inverse}\\
$r_\A(b),\ d_\ell(a),\ s_\ell(a)$ & Spectral radius, left spectral distance, reciprocal-radius supremum & \noteref{sec:inverse}{sec:inverse}\\
$G_b$ & Left inverse family in \eqref{eq:neumann} & \noteref{sec:inverse}{eq:neumann}\\
$L_b$ & Left multiplication by $b$ & \noteref{sec:inverse}{sym:leftmult}\\
$U,K,V,\lambda_0$ & Prescribed domain and compact set, smaller neighborhood and base point & \noteref{sec:inverse}{thm:compact}\\
$E_1,E_2,W$ & Nested compact regions and the larger interior in the proofs & \noteref{sec:lift}{sym:discs}\\
\notegroup{Analytic selection and the fixed complement}
$\mathcal P(E,\A)$ & Uniform closure of $\A$-valued polynomials on $E$ & \noteref{sec:selection}{sym:polycl}\\
$c(\lambda),p_\lambda,e$ & Holomorphic left inverse, defect $1-a_\lambda c(\lambda)$, initial defect & \noteref{sec:selection}{sym:defect}\\
$H,u_\lambda$ & Commutator $p'p-pp'$, normalized transport of the defect & \noteref{sec:selection}{sym:transport}\\
$\Lambda_\lambda$ & Coordinate map $x\mapsto eu_\lambda^{-1}x$ into $e\A$ & \noteref{sec:lift}{sym:coordinate}\\
$P,d_j,w$ & Approximating polynomial, its coefficients, fixed idempotent \eqref{eq:w} & \noteref{sec:lift}{eq:w}\\
$h_\lambda,k_\lambda$ & $eu_\lambda^{-1}w$ and its inverse in $e\A e$ & \noteref{sec:lift}{sym:corner}\\
$q_\lambda,G(\lambda)$ & $L_{q_\lambda}$ projects onto $w\A$ and $G(\lambda)$ is the compatible left inverse & \noteref{sec:lift}{sym:projection}\\
\hline
\end{tabular*}
\endgroup

\par\medskip
\Needspace{9\baselineskip}
\subsection*{AI declaration}
In Section 1, I trace how the earlier work shaped my approach and describe when AI entered the investigation and what it contributed. This investigation grew out of several years of work on related problems in operator theory. I first encountered some of those questions in remarks and problem lists, and studying them helped me see what a successful argument for the present problem would have to accomplish. 

\Needspace{14\baselineskip}

\end{document}